\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Ambiguity and implication testing for random subgroups}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Worst-Case Ambiguity and Implication Testing for Random Subgroups},
  pdfkeywords={finite groups, random subgroups, mixture models, minimax risk, implication testing}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\gen}[1]{\langle #1\rangle}

\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\core}{core}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Worst-Case Ambiguity and Implication Testing\\ for Random Subgroups}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A batch consists of $t$ independent uniform draws from a hidden subgroup of a known finite group. The subgroup is resampled from an arbitrary mixing law for each batch. For a fixed target subgroup, how much can the probability of containment vary between mixing laws that induce identical tuple distributions? Over all groups and targets this ambiguity has order $2^{-t(t+1)/2}$. For finite $2$-groups we compute the supremum exactly for every $t$. The extremal interpolation nodes change at $t=5$. For general groups we control a subgroup-lattice inverse by the size of a coset orbit and estimate the growth of the observed orbit. The resulting score yields minimax squared error asymptotic to $\sqrt{\log_2 N}/(4N)$ for $N$ draws in equal batches and of order $1/N$ for variable lengths fixed in advance. To test simultaneous implications with violation probabilities zero or at least $\gamma$, length $\sqrt{2\log_2(1/\gamma)}+O(1)$ suffices with unlimited batches. Achieving optimal total cost requires a longest batch of at least $\log_2(1/\gamma)-O(1)$ in the worst case.
\end{abstract}


\section{How much can identical observations conceal?}

Let $G$ be a known finite group. A hidden subgroup $C$ is drawn with law $\pi$ on the set of all subgroups of $G$. Conditional on $C$, we observe $t\ge1$ independent uniform elements of $C$, with replacement. We retain the ordered tuple of actual group elements, including repetitions. Its distribution is
\[
       P_t^\pi(x)=\sum_{C\ge\gen{x_1,\ldots,x_t}}\pi(C)|C|^{-t}.
\]
Each new batch uses a fresh independent draw of $C$. We impose no restrictions on the support of $\pi$. For a specified $U\le G$, write
\[
                 \theta_U(\pi)=\Pr_\pi(C\le U).
\]
For example, if $U$ is a point stabilizer, $\theta_U$ is the probability that the entire hidden subgroup fixes that point.

Even exact knowledge of $P_t^\pi$ can leave $\theta_U$ undetermined. In $\F_2^2$, take $U=\{0\}$. Choosing a line uniformly gives the same one-draw law as choosing the zero subgroup with probability $1/3$ and the whole group otherwise. The identity has probability $1/2$ and each other element has probability $1/6$ under both laws. Yet the two containment probabilities differ by $1/3$.

To measure this ambiguity, set
\begin{equation}\label{eq:def}
 \Delta_t(G,U)=\max_{\pi,\pi':\,P_t^\pi=P_t^{\pi'}}
              |\theta_U(\pi)-\theta_U(\pi')|,\qquad
 \delta_t=\sup_{G,\,U\le G}\Delta_t(G,U).
\end{equation}
The maximum for a fixed pair exists by compactness. The outer supremum allows the group and the target to change with $t$. For a fixed finite group every subgroup can eventually be generated by $t$ elements, at which point the triangular system in Section~\ref{sec:score} determines the entire mixing law.

\subsection{Results}
Throughout, $\log$ means $\log_2$, and $\ln$ is the natural logarithm. Put
\[
 d_t=2^{-t(t+1)/2},\qquad
 A_t=\prod_{i=1}^t(2^i-1),\qquad B_t=\prod_{i=1}^t(2^i+1).
\]
\begin{theorem}[Worst-case ambiguity]\label{thm:main}
There is an absolute constant $L$ such that for every positive integer $t$,
\begin{equation}\label{eq:main}
       \frac{2}{A_t+B_t}\ \le\ \delta_t\ \le\
       \min\{1/t!, Ld_t\}.
\end{equation}
The first two suprema are $\delta_1=1/2$ and $\delta_2=1/9$. Neither is attained by a finite pair. As $t\to\infty$,
\[
                  \log\delta_t=-\tfrac12t^2-\tfrac12t+O(1).
\]
For every $G,U,t$ there is a statistic $Z_{U,t}\in[-1,1]$ of one batch such that, for every fixed hidden subgroup $C$,
\begin{align}
 |\E_C Z_{U,t}-\ind_{\{C\le U\}}|&\le Ld_t,\label{eq:bias}\\
 \E_C\big[(Z_{U,t}-\ind_{\{C\le U\}})^2\big]&\le L2^{-t}.\label{eq:noise}
\end{align}
Here $\E_C$ averages only the draws within a batch. The target need not be normal.
\end{theorem}

Write $\delta_t^{(2)}$ for the supremum restricted to finite $2$-groups. Theorem~\ref{thm:dyadic} computes it exactly. It equals $2/(A_t+B_t)$ for $t\le4$ and is strictly larger for every $t\ge5$. For instance, the bound on $\delta_5$ improves from $1/42750$ to $1/42526$. Elementary abelian groups suffice to approach the supremum. Whether other finite groups can give larger ambiguity for $t\ge3$ remains open here.

The uniform bias in~\eqref{eq:bias} decays much faster than the mean squared error in~\eqref{eq:noise}. The two rates govern different aspects of sampling.

\begin{itemize}
\item \emph{Estimation.} For a total of at most $N$ draws, equal batch lengths give worst-case minimax mean squared error asymptotic to $\sqrt{\log N}/(4N)$. Allowing different lengths chosen before sampling gives order $1/N$ (Theorem~\ref{thm:risk}).
\item \emph{Implications.} Suppose each of $m$ specified implications has counterexample probability zero or at least $\gamma$. With unlimited independent batches, the smallest universally sufficient common length is $\sqrt{2\log(1/\gamma)}+O(1)$. Minimizing total cost gives a different choice. Length $\lceil\log(4/\gamma)\rceil$ attains the optimal cost order $\gamma^{-1}\log(1/\gamma)\log(m/\alpha)$ for joint error probability at most $\alpha$ (Theorem~\ref{thm:test}).
\end{itemize}

\subsection{Related work and proof strategy}
Grouped observations have been used to identify an entire mixing distribution under conditions on the number or independence of its components~\cite{VS,VSait}. Chen, De and Vijayaraghavan~\cite{CDV} study recovery of two subspaces from a mixture of their uniform laws. Our question concerns one functional, an unrestricted number of possible components, and arbitrary finite groups. The target is the mass of a downward closed set of subgroups. Its ambiguity measures the diameter of the possible parameter values at a fixed observation law.

Matching moments to obtain indistinguishable mixtures is a classical method of functional estimation~\cite{WY,PW}. Section~\ref{sec:witness} applies it to a geometric grid. We also show why observing just the membership bits $\ind_{\{X_i\in U\}}$ changes the exponent. The finite moment weights for both node sets occur in the matrix rank problem of Sherstov and Storozhenko~\cite{SS}. We use them to construct equal laws of labelled tuples, evaluate the resulting gaps, and prove optimality on the entire binary grid.

The same observation model is considered in the author's study of identifiability and stability~\cite{Li}. Both analyses group tuples by their generated subgroup, pass to faithful coset actions and condition on generation in a quotient. That work gives sharp stability when the functional is identifiable. Here the functional can fail to be identifiable. We need quantitative decay of the inverse with the orbit size, and a bound for the error made by discarding large observed orbits. All arguments needed here are given below.

The upper bound for complete tuples over arbitrary groups is the main difficulty. Two steps account for the linear term in the logarithm.
\begin{enumerate}
\item For the subgroup generated by the observations, let $r$ be the size of its orbit of the coset $U$ in $G/U$. We keep a M\"obius inverse only for $r\le 2^t$. On that range we bound its magnitude by a constant times
\[
                           r^{-t}2^{(\log r)(\log r-1)/2}.
\]
The bound must remain uniform through repeated extensions with conditional generation probability $1/2$.
\item If the hidden orbit is larger than $2^t$, the observed orbit can still be small. A convexity argument using the overlap of an orbit with a random translate bounds the expectation of the same weight by a constant times $d_t$.
\end{enumerate}
Section~\ref{sec:score} proves the second step and reduces the first to a statement about finite groups. Sections~\ref{sec:lift} and~\ref{sec:inverse} prove that statement. We use Hall's generating-tuple inversion~\cite{Hall} and two finite-group bounds on cohomology and maximal subgroups~\cite{AG,BEJ}. The group-theoretic inputs rely on the classification of finite simple groups. The statistical arguments in Sections~\ref{sec:risk} and~\ref{sec:test} can be read directly after Sections~\ref{sec:witness} and~\ref{sec:score}. No computational efficiency assumption is made about subgroup enumeration.

\section{Indistinguishable subspace mixtures}\label{sec:witness}

\subsection{From moments to labelled tuples}
\begin{lemma}[A finite witness and a limiting bound]\label{lem:binary}
For $U=\{0\}$ in $\F_2^{t+1}$, there are two laws with the same $t$-tuple distribution and containment probabilities $1/B_t$ and zero. Allowing arbitrarily large finite dimensions gives $\delta_t\ge 2/(A_t+B_t)$.
\end{lemma}
\begin{proof}
Work in $\F_2^r$ with $r\ge t+1$. Given a dimension $j$, choose a $j$-subspace uniformly. Write $x_j=2^{-j}$. A specified tuple of rank $a$ then has probability
\[
  2^{-jt}\prod_{i=0}^{a-1}\frac{2^j-2^i}{2^r-2^i}
   =x_j^{t-a}\prod_{i=0}^{a-1}\frac{1-2^ix_j}{2^r-2^i}.
\]
Indeed, the product on the left is the probability that a fixed independent $a$-tuple lies in the random subspace, by counting ordered independent tuples. For $j<a$ the product vanishes. Thus equal moments through degree $t$ on the grid $\{x_j\}$ imply equality of the complete labelled laws.

Use the $t+2$ nodes $x_0,\ldots,x_t,x_r$. There is a unique signed vector on them with first entry one and all moments of orders $0,\ldots,t$ zero, by Vandermonde invertibility. Its positive and negative parts have equal mass. Normalize each to a probability law. Only the positive part charges the zero subgroup, so the gap is two divided by the sum of the absolute weights.

For $r=t+1$, the weights in order are the coefficients of
$\prod_{i=0}^t(1-2^iz)$. Evaluation at $z=2^{-k}$ gives the moment of order $k$, and evaluation at $-1$ gives the sum of absolute weights $2B_t$.
As $r\to\infty$, $x_r\to0$ and the limiting nodes remain distinct. The weights therefore converge. Their first $t+1$ limits are the coefficients of $Q(z)=\prod_{i=1}^t(1-2^iz)$, which annihilate moments $1,\ldots,t$. The last limit is $-Q(1)$ to cancel the total mass. The absolute sum tends to $Q(-1)+|Q(1)|=B_t+A_t$. Only finite groups are used before taking the supremum.
\end{proof}

There is also a fixed-dimension construction for the gap $1/B_t$ from subspace trades. See Cho~\cite{Cho98,Cho} and Krotov~\cite[Theorem~1 and Section~3.3]{Krotov}. In dimension $2t+2$, two disjoint families of $(t+1)$-subspaces of size $B_t$ have equal incidence counts at every $t$-subspace. Summing over $t$-subspaces containing a fixed smaller subspace gives equal counts there too, since each containing member contributes the same number of intermediate subspaces. The uniform laws on the families have identical records. Taking one member as target gives the stated gap. Lemma~\ref{lem:binary} instead uses a trivial target and varying dimensions, yielding the larger limiting lower bound.

For an upper bound we can always discard information. Write $I_i=\ind_{\{X_i\in U\}}$ and let $\Delta_t^{\rm bit}(G,U)$ and $\delta_t^{\rm bit}$ denote the two quantities in~\eqref{eq:def} when only these bits are observed. Conditional on $C$, the bits are independent with success probability
\[
                 x=[C:C\cap U]^{-1},\qquad
                 \ind_{\{C\le U\}}=\ind_{\{x=1\}} .
\]
Equal bit laws are equivalent to equal moments of $x$ through order $t$. Take products of bits for one direction and expand string probabilities for the other. In particular, any polynomial of degree at most $t$ approximating $\ind_{\{x=1\}}$ with uniform error $\varepsilon$ on the possible values of $x$ gives an ambiguity bound of $2\varepsilon$.

\subsection{The exact supremum for finite two-groups}

\begin{theorem}[Binary indices]\label{thm:dyadic}
Set $C_t=d_t^{-1}$, $c_t=(1-2^{-t})^{-1}$ and
\[
  D_0=A_t+B_t,\qquad
  D_1=(1-c_t)B_t+2c_t C_t+(1+c_t)A_t .
\]
With $D=\min(D_0,D_1)$, the supremum over finite $2$-groups is
\begin{equation}\label{eq:grid}
   \delta_t^{(2)}=\frac{2}{D}=
   \begin{cases}2/D_0,&t\le4,\\2/D_1,&t\ge5.\end{cases}
\end{equation}
The same value holds for membership bits alone on this class. Neither supremum is attained. Moreover
\[
 \lim_{t\to\infty}\frac{\delta_t^{(2)}}{d_t}
        =\left(1+\prod_{i=1}^{\infty}(1-2^{-i})\right)^{-1}.
\]
\end{theorem}

\begin{proof}
\emph{Two choices of nodes.}
In Lemma~\ref{lem:binary} keep $x_0,\ldots,x_{t-1}$ and $x_r$, with $r>t+1$. The remaining node is either $x_t$ or $x_{t+1}$. On either set of $t+2$ distinct nodes the signed weights annihilating moments through degree $t$ are proportional to
\[
                       \frac1{\prod_{v\ne w}(w-v)}
                 \quad\text{at node }w .
\]
This follows by taking leading coefficients in Lagrange interpolation. Normalize the weight at $1$ to one. The signs alternate in decreasing order of nodes.

As $x_r\to0$, the first choice gives $Q$ and absolute sum $D_0$ as above. For the second choice use
\[
                          R(z)=(1+c_t z)Q(z).
\]
The coefficient of $z^t$ is zero since the leading two coefficients of $Q$ are $(-1)^t C_t$ and $(-1)^{t-1} C_t(1-2^{-t})$. Assign the coefficient of $z^j$ to $x_j$ and put $-R(1)$ at zero. This cancels the total mass, while $R(2^{-i})=0$ for $1\le i\le t$ cancels the positive moments. The coefficient of $z^{t+1}$ has sign $(-1)^t$ and magnitude $c_t C_t$. Thus the absolute sum is $R(-1)+2c_t C_t+|R(1)|=D_1$. Recomputing the weights at each finite $r$ and taking limits proves the lower bound for labelled tuples.

Put $u_t=(B_t-A_t)/C_t$. It increases strictly, being the difference of the increasing and decreasing products $\prod_{i=1}^t(1\pm2^{-i})$. We have
\[
 D_1-D_0=c_t C_t(2-u_t),\quad
 u_4=495/256<2,\quad u_5=32985/16384>2,\quad u_t<\exp(1).
\]
This identifies the smaller denominator in~\eqref{eq:grid}. The limit follows on dividing $D_1$ by $C_t$.

\emph{The matching polynomial.}
For a $2$-group, $x$ is a power of $1/2$. In the variable $y=2^tx$ the target is $2^t$. The other possible points are $2^{t-1},2^{t-2},\ldots$ tending to zero. Take $a=1$ for $t\le4$ and $a=1/2$ otherwise. Let $p$ have degree at most $t$ and interpolate
\[
       p(z_j)=(-1)^j,\qquad
       z_0=0,\quad z_1=a,\quad z_j=2^{j-1}\quad(2\le j\le t).
\]
The points $z_t,\ldots,z_0$ are precisely the nontarget nodes of the chosen limiting vector after rescaling. Their signed contributions to $p$ all have sign $(-1)^{t+1}$. Moment cancellation therefore gives
\begin{equation}\label{eq:contact}
                         (-1)^t p(2^t)=D-1 .
\end{equation}
The other signed vector has one positive node outside this interpolation set, apart from the target. At this omitted node the alternating value would be $-1$. Its weight has magnitude $c_t C_t$ for $R$ and $C_t$ for $Q$. Subtracting the moment identities, with the correction for this one value, gives
\[
  1+p(1/2)=\frac{D_1-D_0}{c_t C_t}=2-u_t\quad(t\le4),\qquad
  1+p(1)=\frac{D_0-D_1}{C_t}=c_t(u_t-2)\quad(t\ge5).
\]
Both right sides lie strictly between zero and two, using $c_t\le32/31$ in the second case.

\emph{The remaining tail.}
Let $L_j$ denote the Lagrange basis polynomials for $z_0,\ldots,z_t$. For $0<y\le1/4$ the odd-indexed $L_j(y)$ are positive by the signs of the factors, and $p(y)=1-2\sum_{j\ {\rm odd}}L_j(y)$. First,
\[
 L_1(y)\le\frac ya\prod_{k=2}^t(1-a/z_k)^{-1}\le 8/9 .
\]
Indeed for $a=1$ the bound is at most $(1/4)/[(1/2)(3/4)(7/8)]=16/21$. For $a=1/2$ use $\prod_{\ell\ge2}(1-2^{-\ell})\ge(3/4)(1-\sum_{\ell\ge3}2^{-\ell})=9/16$. This also gives $\prod_{\ell\ge1}(1-2^{-\ell})^{-1}<4$. For $j\ge3$ the factors from $2\le k<j$ have magnitude at most one since $z_j\ge2z_k$. Those from $k>j$ have product less than four by the last bound. Consequently
\[
       |L_j(y)|\le\frac{4y(a-y)}{z_j(z_j-a)}\le z_j^{-2},
\]
using $y(a-y)\le3/16$ and $z_j-a\ge 3z_j/4$. The odd sum is at most $8/9+\sum_{j\ge3}4^{1-j}=35/36$. This proves $|p(y)|<1$ on the tail.

By~\eqref{eq:contact}, $(-1)^t p(2^tx)/D$ approximates the indicator with error at most $1/D$ on the whole grid. This proves the upper bound even for bits. Equality of the ambiguity with $2/D$ would force both index distributions to be supported on points of maximal absolute error. Zero is unavailable, leaving only the target and $t$ positive interpolation nodes. Equal moments through degree $t$ on these points imply equal laws by Vandermonde invertibility, a contradiction.
\end{proof}

\paragraph{Relation to rank approximation.}
The finite signed vectors for both node choices are special cases of Sherstov and Storozhenko~\cite[Corollary~2.16 and Lemma~3.9 of the full version]{SS}. In their notation take $q=2$, $n=r$, $\ell=0$ and $(k,m)=(t,0)$ or $(t+1,1)$. Their support and orthogonality conditions determine the same weights up to normalization. Here the quantity to optimize is mass at the zero subgroup. The calculation of the two limiting masses and the matching approximation on every dyadic node address that objective.

\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Batch length $t$ & 1 & 2 & 3 & 4 & 5\\
\midrule
Gap in dimension $t+1$ & $1/3$ & $1/15$ & $1/135$ & $1/2295$ & $1/75735$\\
Limit with node $x_t$ & $1/2$ & $1/9$ & $1/78$ & $1/1305$ & $1/42750$\\
Supremum $\delta_t^{(2)}$ & $1/2$ & $1/9$ & $1/78$ & $1/1305$ & $1/42526$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Arbitrary indices and the cost of retaining only bits}

\begin{proposition}[Finite target index]\label{prop:index}
Let $M=[G:U]$. For $M\le2$ both ambiguities are zero. For $M>2$ the Chebyshev polynomial $T_t$ of the first kind gives
\[
  \Delta_t(G,U)\le\Delta_t^{\rm bit}(G,U)
  \le \frac{2}{1+T_t((3M-2)/(M-2))}
  <\frac{2}{1+T_t(3)} .
\]
In particular $\delta_1=\delta_1^{\rm bit}=1/2$ and $\delta_2=\delta_2^{\rm bit}=1/9$, with no maximizing finite pair in either case.
\end{proposition}
\begin{proof}
The index $[C:C\cap U]$ is an orbit size at most $M$. For $M\le2$ the first moment determines the mass at one. Otherwise put $y(x)=(2x-1/M-1/2)/(1/2-1/M)$. This maps $[1/M,1/2]$ onto $[-1,1]$ and $1$ to $a_M=(3M-2)/(M-2)>3$. The polynomial
\[
                    \frac{1+T_t(y(x))}{1+T_t(a_M)}
\]
equals one at $x=1$ and lies between zero and $2/(1+T_t(a_M))$ off the target, since $T_t(\cos s)=\cos(ts)$. Equal expectations give the bound by subtracting the two errors. Strictness follows from $T_t(\cosh s)=\cosh(ts)$. Now $T_1(3)=3$, $T_2(3)=17$ and Lemma~\ref{lem:binary} supplies the matching lower bounds.
\end{proof}

For $t=1$ the finite bound is sharp when $M=2^r>2$. In $\F_2^r$ take $U=\{0\}$. A uniform random line and a mixture choosing zero with probability $(M-2)/(2(M-1))$ and the whole space otherwise give the same one-draw law. Both give mass $1/2$ to zero and distribute the rest uniformly on nonzero vectors.

\begin{proposition}\label{prop:bits}
For every $t\ge1$,
\[
  \frac{1}{2^t(t+2)^t}\le\delta_t^{\rm bit}\le\frac1{t!}.
  \qquad\text{Thus}\qquad \log\delta_t^{\rm bit}=-t\log t+O(t).
\]
\end{proposition}
\begin{proof}
The conditional mean of $\prod_{i=1}^t ((i+1)I_i-1)/i$ is one at $x=1$ and zero at $1/2,\ldots,1/(t+1)$. On the remaining reciprocal integers the product of means has sign $(-1)^t$ and absolute value at most $1/t!$. Hence its error lies in a common interval of length $1/t!$. This proves the upper bound, also for $\delta_t$.

Take a cyclic group of order $(t+2)!$ and the trivial target. On its subgroups of orders $j=1,\ldots,t+2$ assign signed weights $(-1)^{j-1}\binom{t+1}{j-1}j^t$. Moments of orders $0$ through $t$ vanish by taking the $(t+1)$st finite difference of $j^{t-k}$ for $0\le k\le t$. The first weight is one and the absolute sum is at most $2^{t+1}(t+2)^t$. Normalizing the two signs proves the claim.
\end{proof}

\section{The estimator and the growth of an orbit}\label{sec:score}

\subsection{Inversion at a fixed index}

Let $K$ be a finite group, $A\le K$, and $m=[K:A]$. For $D\le K$ put
$m_D=[D:D\cap A]$. This is the size of the orbit of the base point $A$ under $D$ on the left cosets $K/A$, so $m_D\le m$. A subgroup is \emph{$t$-generated} if it can be generated by at most $t$ elements. Write $\mu$ for the M\"obius function of the subgroup lattice, with $\sum_{J\le D\le K}\mu(D,K)=\ind_{\{J=K\}}$. Define
\begin{equation}\label{eq:transforms}
    h_t(K)=\sum_{D\le K}\mu(D,K)|D|^t,\qquad
    a_t(K,A)=\sum_{D\le A}\mu(D,K)|D|^t .
\end{equation}
The first number counts ordered generating $t$-tuples~\cite{Hall}, since $|K|^t=\sum_{D\le K}h_t(D)$. The second satisfies
\begin{equation}\label{eq:sum}
                 \sum_{D\le K}a_t(D,D\cap A)=|K|^t\ind_{\{K\le A\}} .
\end{equation}
For $h_t(K)>0$ write $\omega_t(K,A)=a_t(K,A)/h_t(K)$. This score is one for $A=K$. For a fixed target, the likelihood is constant on the tuples generating the same subgroup. Averaging within each class leaves one row for each $t$-generated subgroup. For instance, $a_t(K,A)$ can be computed from~\eqref{eq:sum} by subtracting the terms for proper subgroups in order of size. If all subgroups occur, the matrix with entries $h_t(D)\ind_{\{D\le C\}}|C|^{-t}$ is triangular with nonzero diagonal when indexed by subgroup size.

We will use the following group-theoretic estimate. Its first assertion handles subgroups that cannot occur as generated subgroups but still enter~\eqref{eq:sum}.
\begin{theorem}[Inverse estimate]\label{thm:inv}
Let $t\ge256$ and $m=[K:A]\le2^t$. If $h_t(K)=0$ then $a_t(K,A)=0$. Otherwise, with $n=\log m$, we have
\begin{equation}\label{eq:inverse}
  |\omega_t(K,A)|\le L_0 W_0(m),\qquad
  W_0(m)=2^{-tn+n(n-1)/2}
\end{equation}
for an absolute $L_0$. In addition $|\omega_t(K,A)|\le 30\cdot 2^{160-t}$ when $m>1$.
\end{theorem}

For $t\ge256$ and any pair of index at most $2^t$, the statistic $\omega_t$ applied to the generated subgroup and the intersected target has conditional mean equal to the containment indicator for \emph{every} hidden subgroup, by~\eqref{eq:sum}. Theorem~\ref{thm:inv} is proved in Section~\ref{sec:inverse}. The numerical threshold keeps the estimates simple and is not claimed to be optimal.

\subsection{When the hidden orbit exceeds the cutoff}

\begin{lemma}[Orbit moment]\label{lem:orbit}
Let a finite group act transitively on $M\ge 2^t$ points. Let $r_i$ be the orbit size of a fixed point under the subgroup generated by the first $i$ independent uniform group elements, starting from $r_0=1$. Then
\[
       \E[W_0(r_t)\ind_{\{r_t\le2^t\}}]
       \le d_t\prod_{j=0}^\infty(1+2^{-j}).
\]
\end{lemma}
\begin{proof}
For $i\ge0$ and $r\ge1$ put $x=\min(\log r,i)$ and $f_i(r)=2^{-ix+x(x-1)/2}$. We have $f_0\equiv1$. For $i>0$ and $r<2^i$ the derivative is $f_i(r)(\log r-i-1/2)/r$, negative and increasing. At $2^i$ the derivative jumps up to zero. Thus $f_i$ is convex and nonincreasing. Direct substitution gives
\[
   f_{i+1}(2r)=2^{-i-1} f_i(r),\qquad
   r f_{i+1}(r)\le f_i(r)\quad (r\le2^{i+1}).
\]
The second relation is an equality for $r\le 2^i$. For $i\le\log r\le i+1$ the logarithm of the ratio is $(\log r-i)(\log r-i-1)/2$.

Condition on the first $i$ draws and write $B$ for the current orbit of size $r$. For the next draw $g$, the enlarged orbit contains $B\cup gB$. The overlap fraction $s=|B\cap gB|/r$ has conditional mean $r/M$ by transitivity. The chord inequality between $r$ and $2r$ yields
\[
 f_{i+1}(r_{i+1})\le f_{i+1}((2-s)r)
        \le (1-s) f_{i+1}(2r)+s f_{i+1}(r).
\]
For $r\le2^{i+1}$ the conditional mean is at most $(2^{-i-1}+1/M)f_i(r)$. For larger $r$ the value is already constant at $2^{-i-1}f_i(r)$. Iterating from $f_0(1)=1$ gives $d_t\prod_{i=0}^{t-1}(1+2^{i+1}/M)$ as an upper bound. Use $M\ge2^t$ and $f_t=W_0$ below the cutoff.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} given Theorem~\ref{thm:inv}]
For $t\ge256$ let $D$ be the subgroup generated by the batch and $r=[D:D\cap U]$. Set
\begin{equation}\label{eq:score}
 Z_{U,t}=
 \begin{cases}
 \omega_t(D,D\cap U),&r\le2^t,\\
 0,&r>2^t .
 \end{cases}
\end{equation}
The statistic lies in $[-1,1]$ by Theorem~\ref{thm:inv}. For fixed $C$ put $M=[C:C\cap U]$. When $M\le2^t$ all possible $D$ pass the cutoff, and~\eqref{eq:sum} gives exactness. When $M>2^t$, the group $C$ acts transitively on its orbit of $U$ in $G/U$. Lemma~\ref{lem:orbit} and~\eqref{eq:inverse} give $\E_C|Z_{U,t}|=O(d_t)$.

If $C\le U$, the score is always one. Otherwise the probability of $r=1$ is $M^{-t}\le2^{-t}$. On all other tuples the magnitude is $O(2^{-t})$, proving~\eqref{eq:noise}. For $t<256$ use $\ind_{\{X\in U^t\}}$ and increase the absolute constants. Two identical observation laws give the same mean of the score, so their target difference is at most twice the uniform bias. Lemma~\ref{lem:binary}, Propositions~\ref{prop:index} and~\ref{prop:bits}, and the convergence of $\prod_{i\ge1}(1+2^{-i})$ finish the proof.
\end{proof}

\section{Lifts and changes in orbit size}\label{sec:lift}

Fix $t\ge256$, $A\le K$ and $1\le m=[K:A]\le2^t$. Recall $m_D=[D:D\cap A]$ and write $n=\log m$. The role of this section is to bound how often a proper subgroup reached by random lifting has a substantially smaller orbit than $K$. The inverse can grow rapidly when that happens.

\subsection{Weights and conditioning}
Use the weight
\begin{equation}\label{eq:weight}
 W(m)=2^{-tn+\phi(n)},\qquad
 \phi(n)=\int_0^n\max\{160,s-1/2\}\,ds .
\end{equation}
It is decreasing on $[1,2^t]$, with $W(1)=1$, $W(2)=2^{160-t}$ and
\[
              W_0(m)\le W(m)\le 2^{(160.5)^2/2} W_0(m).
\]
The constant slope near zero permits one estimate for small orbits. Convexity of $\phi$ gives
\begin{equation}\label{eq:ratio}
    \frac{W(ax)}{W(ay)}\le\frac{W(x)}{W(y)}
           \qquad(1\le x\le y,\ a\ge1,\ ay\le2^t).
\end{equation}
Set $\lambda_D=\log(m/m_D)$. Since $m/m_D=[K:D]/[A:A\cap D]$, integration gives
\begin{equation}\label{eq:cost}
 \log\frac{W(m_D)}{W(m)}
 \le \lambda_D(t+1/2-n)+\lambda_D^2/2
 \le (\log[K:D])(t+1/2-n/2).
\end{equation}
Here $0\le\lambda_D\le n$. For $n\le128$ the left side equals $(t-160)\lambda_D$.

The classical lifting formulas of Gasch\"utz count lifts that generate the whole group (see Brown~\cite[Sections~2.2--2.3]{Brown}). We also need the orbit sizes of subgroups generated by unsuccessful lifts.

For $R\trianglelefteq K$, fix any generating $t$-tuple in $K/R$. Lift each entry independently and uniformly to $K$ and write $D$ for the subgroup generated by the lifts. Only the quotient is assumed $t$-generated. A subgroup $M$ with $MR=K$ is a \emph{supplement} of $R$. For every $M\le K$, counting choices in each fiber gives
\[
       \Pr(D\le M)=\ind_{\{MR=K\}}[K:M]^{-t}.
\]
Indeed, for a supplement each fiber has $|M\cap R|$ choices in $M$ among $|R|$. For a nonsupplement the image of $M$ misses some entry of the generating tuple. Inverting these probabilities on the subgroup lattice shows that the entire distribution of $D$ is independent of the prescribed generating tuple. For a supplement $M$, conditional on $D\le M$, the lifts have the analogous law in $M$ through $M\cap R$. We will use this even when $M\cap R$ is not minimal normal in $M$.

\subsection{Counting complements by their effect on the orbit}
Let $N$ be an abelian minimal normal subgroup of $K$ with $N\nleq A$. It is elementary abelian of characteristic $p$. Any proper supplement meets $N$ trivially because the intersection is normalized by the supplement and by $N$. Thus the proper supplements are precisely the complements. When a complement exists, fix one to write $K=N\rtimes Q$ with $Q=K/N$. The module $N$ is irreducible. Write
\[
 E=\End_Q(N),\quad \ell=\log|N|,\quad d=\log|E|,\quad T=C_Q(N).
\]
By Schur's lemma and the finite division ring theorem $E$ is a field, and $\ell/d$ is a positive integer. A complement $D_z$ is the graph of a cocycle $z:Q\to N$, that is, $z(xy)=z(x)+xz(y)$. Denote the space of such maps by $Z^1(Q,N)$. Each complement occurs as $D$ with probability $|N|^{-t}$, because it contains just one lift and that lift generates the complement.

Two facts about the restrictions $\alpha_z=z|_T$ will also be useful in Section~\ref{sec:inverse}.
\begin{lemma}[Restriction to the action kernel]\label{lem:restrict}
Each $\alpha_z$ is a $Q$-equivariant homomorphism $T\to N$. Any $h$ restrictions linearly independent over $E$ give a joint surjection $T\to N^h$. For each restriction at most $|N|^2$ cocycles are possible.
\end{lemma}
\begin{proof}
The first assertion follows from the cocycle identity since $T$ acts trivially. The image of the joint map is a submodule. A proper submodule of the direct sum of $h$ copies of the simple module $N$ is killed by a nonzero module map to $N$, contradicting independence. The kernel of restriction consists of cocycles inflated from $Q/T$. This group acts faithfully and irreducibly on $N$. By Aschbacher and Guralnick~\cite[Theorem~A]{AG}, the first cohomology group, the quotient by the principal cocycles $x\mapsto v-xv$, has order less than $|N|$. There are at most $|N|$ principal cocycles. The trivial action quotient gives the assertion directly.
\end{proof}

\begin{lemma}[Weighted orbit decrease]\label{lem:complements}
For the lifts through $N$ put
\[
 H_N=\E\left[\frac{W(m_D)}{W(m)}\ind_{\{m_D<m\}}\right].
\]
If $|N|>2$ then $H_N\le1/4$. If also $\End_{K/N}(N)=\F_2$ then $H_N\le 33/m$.
For $|N|=2$ we have $H_N\le1$. If $\core_K(A)=\bigcap_{g\in K}gAg^{-1}=1$ in the latter case, then $H_N\le1/2$ unless $K$ is elementary abelian and $A=1$.
\end{lemma}
\begin{proof}
Without a complement $H_N=0$. Suppose first that $N$ has order two. A complement has index two and decreases the orbit size exactly when it contains $A$, in which case $\lambda_D=1$. Let $2^r$ be the number of homomorphisms $K\to C_2$ vanishing on $A$. Either none or half are nonzero on $N$, and their kernels give just these complements. By~\eqref{eq:cost},
\[
                H_N\le 2^{r-1}2^{-t}2^{t+1-n}=2^r/m .
\]
The common kernel of these $2^r$ homomorphisms has index $2^r$ and contains $A$. Thus $2^r$ divides $m$. If $2^r=m$, then $A$ is that normal kernel, proving the exception.

Assume $|N|>2$. Put $B=N\cap A$, $P=AN/N$, $T_0=P\cap T$ and $a=|N/B|$, so $m=a[Q:P]$. The space $B$ is $P$-invariant. The first coordinates of elements of $A$ above $q\in P$ form a coset $y(q)\in N/B$ and $y$ is a cocycle. Set
\[
 P_z=\{q\in P:z(q)+B=y(q)\},\qquad
 W_z=\{(\alpha_z(q)+B)-y(q):q\in T_0\}.
\]
Then $m_{D_z}=[Q:P_z]$ and $\lambda_{D_z}=\log a-\log[P:P_z]$. The map defining $W_z$ is a homomorphism with kernel $T_0\cap P_z$, so $|W_z|\le[P:P_z]$. For every complement decreasing the orbit,
\begin{equation}\label{eq:k}
   0<\lambda_{D_z}\le k:=\log[N/B:W_z]\le\min(\ell,n),
                 \qquad k\in(\log p)\mathbb Z_{>0}.
\end{equation}

\emph{Counting one value of $k$.}
Take a maximal $E$-linearly independent set of restrictions $\alpha_{z_1},\ldots,\alpha_{z_h}$ for that value of $k$. We claim $hk\le n$. The joint image of $T_0$ under $(\alpha_{z_1},\ldots,\alpha_{z_h},y)$ in $N^h\times(N/B)$ has index at most $[T:T_0]a\le m$, by projection to the first $h$ coordinates and Lemma~\ref{lem:restrict}. Yet for any last coordinate $u$, the $i$th coordinate $v_i$ must satisfy $(v_i+B)-u\in W_{z_i}$, leaving just a fraction $2^{-k}$ of its possible values. Thus the index is at least $2^{hk}$. The chosen restrictions span all those in the class, even if the class itself is not a subspace. The number of restrictions is at most $2^{dn/k}$, and the number of complements at most $2^{2\ell+dn/k}$.

When $n\le128$, the contribution of that class to $H_N$ is at most
$2^{-158\ell+dn/k}\le2^{-30\ell}$. If $d=1$ and $\ell\ge2$, it is at most $2^{-158\ell+128}$. Summing over at most $\ell$ classes proves both claims in this range.

\emph{Large orbits.}
For $n>128$, multiply the count by $2^{-\ell t}$ and use~\eqref{eq:cost} with $\lambda_{D_z}\le k$. The logarithm of the contribution is at most
\begin{equation}\label{eq:class}
        2\ell-(\ell-k)(t-n)-(\ell-d/k)n+k(k+1)/2 .
\end{equation}
Except for $k=1$, $d=\ell$, this is at most $-28\ell$. Indeed, for $1<k\le4$ we have $k\ge\log 3$ and the bound is at most $2\ell-(1-1/\log 3)\ell n+10$. For $k\ge4$ use $k^2\le\ell n$ to obtain $(5/2)\ell-\ell n/4$. For $k=1$ and $d<\ell$ use $d\le\ell/2$ to get $2\ell-\ell n/2+1$. These contributions sum to less than $1/100$.

If $d=1$, then $\ell\ge2$ is integral. For $\ell=2$ the bounds for $k=1,2$ are $5-n$ and $7-3n/2$, giving a sum at most $33/m$. For $\ell=3$ each bound is at most $12-2n$. For $\ell\ge4$ the bound for $k=1$ is at most $2\ell-(\ell-1)n+1$, and for $k\ge2$ it is at most $(5/2)\ell-(\ell-1)n/2$. The latter dominates both. After adding $\log\ell$ it is at most $-n$ already at $\ell=4$ and decreases thereafter.

\emph{The remaining scalar action.}
If $k=1$ and $d=\ell>1$, $N$ is a line over $E$ in characteristic two. The group $Q/T$ acts by scalars and has odd order $b\ge3$ by irreducibility over $\F_2$. The preimage of $W_z$ in $N$ is a $P$-invariant hyperplane. Indeed the restriction of the cocycle $z\bmod B-y$ to $T_0\trianglelefteq P$ is equivariant. A nonidentity scalar cannot preserve such a hyperplane, since it would act trivially on the one-dimensional binary quotient while its difference from the identity is invertible. Hence $P\le T$.

There are $a-1$ hyperplanes in $N/B$. For one realized hyperplane fix $z_0$ giving it. The differences $\alpha_z-\alpha_{z_0}$ map $P$ into its preimage. If $h$ differences are independent, their joint map on $T$ is onto $N^h$ and sends $P$ into the product of $h$ copies of that hyperplane. Hence $2^h\le[T:P]=m/(ab)$. For each restriction at most $|N|$ cocycles occur, since averaging over the odd order group $Q/T$ makes every cocycle on it principal. Consequently the number of complements in this case is at most
\[
                  (a-1)2^{\ell(1+n-\log a-\log b)} .
\]
Using $(a-1)a^{-\ell}\le2^{-\ell}$ for powers $a\ge2$ of two and $\lambda_{D_z}\le1$, its contribution is at most $2^{1-\ell\log b-(\ell-1)(t-n)}\le2/9$. Adding $1/100$ still gives less than $1/4$.
\end{proof}
\subsection{Maximal supplements and general normal subgroups}

\begin{lemma}[Counting maximal supplements]\label{lem:cores}
Suppose $\core_K(A)=1$ and $N$ is a nonabelian minimal normal subgroup of $K$. Among maximal subgroups $M$ with $MN=K$ there are at most $j^2$ of each index $j\ge5$ with core $C_K(N)$. All remaining ones have index $|N|\ge60$ and there are at most $m|N|^2$ of them. No smaller index than five occurs.
\end{lemma}
\begin{proof}
Let $C_0=C_K(N)$ and $D=\core_K(M)$. Then $D\cap N=1$, so $D\le C_0$. In the faithful primitive coset action of $K/D$, the image of $N$ is isomorphic to $N$, a direct product of nonabelian simple groups. In particular $j\ge5$. Its centralizer in $K/D$ is $C_0/D$, since $[x,N]\le D$ implies $[x,N]=1$. For each fixed $D$, the number of possible $M$ of index $j$ is at most $j^2$, by Pyber's bound on core-free maximal subgroups in $K/D$ recorded in~\cite[Theorem~1.5]{BEJ}.

For $D<C_0$ the two commuting nontrivial normal subgroups are transitive, since their orbits are invariant partitions. Each acts regularly, since any point stabilizer in one fixes all points by transitivity of the other. Hence $j=|N|=|C_0/D|$. Also $C_0/D$ is minimal normal, since any nontrivial normal subgroup it contains must be transitive. It is centerless, being the right regular group commuting with the left regular action of $N$.

Fix a chief series of $K$ passing through $C_0$, that is, a maximal chain of $K$-normal subgroups passing through $C_0$. Moving up to $C_0$, take the first step $Y<X$ with $X\nleq D$. Then $XD=C_0$ and $X\cap D=Y$ by minimality of both factors. The action of $C_0$ on $X/Y$ identifies with conjugation on $C_0/D$, so its kernel is precisely $D$. Thus distinct cores require distinct factors of order $|N|$. For any prime $p\mid |N|$ their number is at most $v_p(|K|)\le v_p(m!)<m$, since $K$ embeds in the symmetric group on $m$ points. Here $v_p$ denotes the exponent of $p$ in an integer.
\end{proof}

\begin{lemma}[Conditional moment]\label{lem:lifts}
For the prescribed lifts through any $R\trianglelefteq K$,
\begin{equation}\label{eq:lift}
            \E W(m_D)\le [R:R\cap A]\,W(m).
\end{equation}
When $\core_K(A)=1$ and $R=N$ is nonabelian minimal normal,
\begin{equation}\label{eq:nonab}
          \E[W(m_D)\ind_{\{D<K\}}]\le 2^{-12}W(m).
\end{equation}
\end{lemma}
\begin{proof}
Induct on $|K|$, starting with the immediate case $R=1$. At a given order treat a minimal normal $R=N$ first. Put $a=[N:N\cap A]$. If $a=1$, all supplements have orbit size $m$. If $a>1$ and $N$ is abelian, Lemma~\ref{lem:complements} gives the factor $1+H_N\le2\le a$.

For nonabelian $N$ and nontrivial core $V=\core_K(A)$, projection to $K/V$ preserves orbit sizes. The projected lifts through $NV/V$ are uniform over the prescribed tuple in $K/NV$, which still generates. The relative index is still $a$, so induction proves~\eqref{eq:lift}. Suppose now the action is faithful. Every proper $D$ is contained in some maximal supplement $M$ of index $j$. Given $D\le M$, induction in $M$ through $M\cap N$ applies, with target $M\cap A$ and relative index at most $a$. Including the probability of this event, its contribution relative to $W(m)$ is at most
\[
                    a j^{-t}\frac{W(m_M)}{W(m)} .
\]
For $n\le128$, using the constant slope and Lemma~\ref{lem:cores}, the sum over maximal supplements is at most
\[
            2^{128}\sum_{j\ge5}j^{-158}+2^{256}60^{-158}<2^{-12}.
\]
For $n>128$, use~\eqref{eq:cost} and $a\le2^n$. The sum is bounded by
\[
    2^n\sum_{j\ge5} j^{(5-n)/2}+2^{2n}60^{(5-n)/2}<2^{-12}.
\]
Indeed $\sum_{j\ge5}j^{-u}\le5^{-u}(1+5/(u-1))$ for $u>1$. Both terms in the second bound decrease for $n\ge128$, and substitution at $128$ suffices. This proves~\eqref{eq:nonab} and gives~\eqref{eq:lift} since $1+2^{-12}\le a$.

For nonminimal $R\ne1$ choose a minimal normal $N\le R$ and put $a=[N:N\cap A]$. First project the lifts to $K/N$, with target $AN/N$. Denote the generated subgroup there by $\bar D$, its orbit size by $u$ and its full preimage by $J$. Then $m_J=au$. Given the projected tuple, the lifts in $J$ through $N$ have expected weight at most $aW(au)$, by induction if $J<K$ and by the minimal case if $J=K$. Now $W(au)/W(m)\le W(u)/W(m/a)$ by~\eqref{eq:ratio}. Applying induction in $K/N$ through $R/N$ gives the remaining factor
\[
 [R/N:(R/N)\cap(AN/N)]=[R:R\cap A]/a,
\]
since $R\cap AN=N(R\cap A)$. Multiplying proves~\eqref{eq:lift}.
\end{proof}

\section{Proof of the inverse estimate}\label{sec:inverse}

\subsection{Subgroups with no generating tuple}

For every $N\trianglelefteq K$ with $N\nleq A$ we have
\begin{equation}\label{eq:zero}
                   \sum_{DN=K}a_t(D,D\cap A)=0 .
\end{equation}
Indeed, for $N\le J\le K$ the sum over $D\le J$ vanishes by~\eqref{eq:sum}. Grouping by $DN$ and subtracting in increasing order of $|J|$ gives~\eqref{eq:zero}.

\begin{lemma}[Vanishing at zero generating counts]\label{lem:vanish}
For $t\ge256$ and $[K:A]\le 2^t$, $h_t(K)=0$ implies $a_t(K,A)=0$.
\end{lemma}
\begin{proof}
Choose a counterexample of minimum group order. We must have $A<K$. For any smaller pair in range, the score on generated subgroups is unbiased for every hidden subgroup by~\eqref{eq:sum} and minimality. If $V=\core_K(A)\ne1$, project the samples to $K/V$ and apply that score with target $A/V$. This gives an unbiased score on $K$, since a uniform sample from $C$ projects to a uniform sample from $CV/V$ and $C\le A$ exactly when $CV/V\le A/V$. Write $g(D)$ for the projected score on tuples generating $D$ and set $g(D)=0$ on empty classes. For every $J\le K$,
\[
          \sum_{D\le J}h_t(D)g(D)=|J|^t\ind_{\{J\le A\}} .
\]
By~\eqref{eq:sum} and inversion, $h_t(D)g(D)=a_t(D,D\cap A)$ for each $D$. At $D=K$ this forces $a_t(K,A)=0$. Thus $A$ is core-free.

Every proper quotient $K/R$ with $R\ne1$ must be $t$-generated. Otherwise no supplement of $R$ can be $t$-generated. Every proper supplement has zero transform by minimality, contradicting~\eqref{eq:zero}. Groups needing more generators than all their proper quotients were studied by Dalla Volta and Lucchini~\cite{DL}. We give the argument needed for the index restriction directly.

Take any minimal normal subgroup $N$. All lifts of a generating tuple in $K/N$ generate proper supplements. If $N$ is nonabelian, this contradicts~\eqref{eq:nonab} since $W(m_D)\ge W(m)$. Hence $K=N\rtimes Q$ as in Section~\ref{sec:lift}, and there are exactly $|N|^t$ cocycles on $Q$, one for each lift.

Let $u=\dim_E N$, $f=\dim_{\F_p}N$ and let $h$ be the dimension over $E$ of the restrictions to $T=C_Q(N)$. By Lemma~\ref{lem:restrict}, $h\ge u(t-2)$ and a basis gives a surjection $T\to N^h$. Its kernel $Y$ is normal in $K$, since it is $Q$-invariant and $N$ centralizes $T$. If $Y\ne1$, all the cocycles descend to $Q/Y$. Thus $K/Y=N\rtimes(Q/Y)$ still has $|N|^t$ complements to $N$, exhausting all lifts of any generating tuple of $Q/Y$. This contradicts generation of $K/Y$. Therefore $Y=1$.

Consequently $L=N\times T$ is a normal elementary abelian subgroup isomorphic as a $Q$-module to $N^{h+1}$. Set $k=\operatorname{codim}_{\F_p}(A\cap L)$ in $L$ and $l=[K:AL]$. Then
\begin{equation}\label{eq:dual}
                 m=p^k l,\qquad h+1\le uk,\qquad (h+1)f\le lk .
\end{equation}
To see the inequalities, the translates of the annihilator of $A\cap L$ must span the dual of $L$, since the intersection of all conjugates of $A\cap L$ is trivial. This annihilator has dimension $k$ and is stabilized by $AL$, giving the last inequality. The dual is a sum of $h+1$ copies of the dual of $N$, each of dimension $u$ over its endomorphism field. If $h+1>uk$, a nonzero linear combination of the coordinates over that field kills all $k$ basis vectors of the annihilator. This module map would kill all their translates, a contradiction.

Now $k\ge t-1$ and $m\le2^t$ force $p=2$, $k\le t$ and $l\le2$. For $u\ge2$ the last inequality of~\eqref{eq:dual} fails since $(h+1)f\ge4t-6>2t$. If $u=1$, the action quotient $Q/T$ is a scalar group of odd order. Averaging shows that the kernel of restriction has size at most $|N|$, so $h\ge t-1$. Thus $k=t$ and $l=1$, forcing $f=1$ by~\eqref{eq:dual}. But then $Q=T$, restriction has trivial kernel and $h=t$, again impossible.
\end{proof}

We may now deduce unbiasedness from~\eqref{eq:sum} for \emph{all} pairs in range. In particular, if $K$ is $t$-generated then
\begin{equation}\label{eq:faithful}
        \omega_t(K,A)=\omega_t(K/V,A/V),\qquad V=\core_K(A).
\end{equation}
Indeed, the projected quotient score and the original score are both unbiased on every subgroup and depend only on the generated subgroup. Inversion gives uniqueness on each generating class of positive size.

\subsection{Controlling repeated probabilities of one half}

The zero sum~\eqref{eq:zero} expresses the top score in terms of proper supplements. When the top group is generated with probability $1/2$, the remaining probability is just as large, leaving no margin for a possible increase in weight. We keep track of which modules can produce this equality.

For a $t$-generated group $H$, let $b_H=\dim_{\F_2}\Hom(H,C_2)$. Let $s_H$ count the isomorphism classes of irreducible $\F_2 H$-modules $V$ with
\[
  \dim_{\F_2}V\ge2,\qquad \End_H(V)=\F_2,\qquad |Z^1(H,V)|=|V|^t .
\]
The last value is maximal since evaluation on a generating tuple is injective. Both counts can only decrease under quotients, by inflation.

\begin{lemma}[Bounding the number of module types]\label{lem:budget}
For $t>2$,
\[
                         4(t-2)s_H\le v_2(|H|).
\]
If $N$ is abelian minimal normal in $H$, $|N|>2$, and the probability of generating $H$ by lifting a fixed generating $t$-tuple of $H/N$ is $1/2$, then $\End_{H/N}(N)=\F_2$ and $s_{H/N}<s_H$.
\end{lemma}
\begin{proof}
For each counted $V$ of dimension $f$, apply the restriction argument of Lemma~\ref{lem:restrict} to $H$ acting on $V$. At least $f(t-2)$ independent restrictions on $C_H(V)$ occur. Their joint map gives an equivariant surjection onto $V^{f(t-2)}$. Take a fixed chief series of $H$, intersect with $C_H(V)$ and map to that module. Each nontrivial successive factor is isomorphic with its $H$-action to the corresponding original chief factor. In fact the intersection factor embeds as an invariant normal subgroup of that factor, and passage to the image has invariant kernel. Minimality gives the assertion. The nontrivial image factors are simple modules of type $V$, hence at least $f(t-2)$ original factors have that type. Distinct types use disjoint factors, giving the bound by summing $f^2(t-2)$.

In the second assertion write $H=N\rtimes Q$. Since proper supplements are complements, $|Z^1(Q,N)|=|N|^t/2$. Both $|N|^t$ and the cocycle count are powers of $|\End_Q(N)|$, so the latter field has size two. A cocycle on $H$ with values in $N$ has the form $xq\mapsto f_0(x)+z(q)$ for $x\in N,q\in Q$, $f_0\in\End_Q(N)$ and $z\in Z^1(Q,N)$. Thus $|Z^1(H,N)|=|N|^t$. This module is counted for $H$ but its corresponding quotient module is not counted for $Q$. Inflation preserves distinct classes, proving strict decrease.
\end{proof}

\subsection{Closing the induction}
For $0\le b\le t$ define
\[
    R_b=\prod_{i=1}^b\frac{1+2^{i-t-1}}{1-2^{i-t-1}},\qquad
    F(K,A)=R_{b_H}\big(1+128s_H/m\big),\qquad H=K/\core_K(A).
\]
Here $K$ is $t$-generated, so $b_H\le t$. Since $\ln((1+x)/(1-x))\le3x$ for $0\le x\le1/2$, $R_b\le\exp(3)$. Also $H$ embeds in the symmetric group on $m$ points. Lemma~\ref{lem:budget} gives
\begin{equation}\label{eq:potential}
  1+128s_H/m\le 1+\frac{32}{t-2}<4/3,\qquad 1\le F(K,A)<30 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:inv}]
Lemma~\ref{lem:vanish} proves the first assertion. For the rest we prove
\begin{equation}\label{eq:induct}
                      |\omega_t(K,A)|\le F(K,A)W(m)
\end{equation}
by induction on $|K|$. The case $A=K$ is immediate. By~\eqref{eq:faithful} we may take $A$ core-free. Choose a minimal normal subgroup $N$ of $K$. For a uniform tuple in $K^t$ with generated subgroup $D$, condition on $DN=K$ and write $P$ for the conditional probability that $D=K$, $q=1-P$. Now $P>0$, and the conditional experiment averages the prescribed lifts of Section~\ref{sec:lift}. By~\eqref{eq:zero} and Lemma~\ref{lem:vanish}, the conditional mean of $\omega_t(D,D\cap A)$ is
\[
             \frac{\sum_{DN=K}a_t(D,D\cap A)}{|N|^t h_t(K/N)}=0 .
\]
The denominator counts tuples whose images generate $K/N$. Consequently
\begin{equation}\label{eq:recur}
 P|\omega_t(K,A)|
       \le \E\big[ F(D,D\cap A)W(m_D)\ind_{\{D<K\}}\mid DN=K\big].
\end{equation}
If $N$ is nonabelian,~\eqref{eq:nonab} gives $q\le2^{-12}$ and the right side is at most $30\cdot2^{-12}W(m)$, which suffices.

Suppose $N$ is abelian. If no complement exists, the right side vanishes. Otherwise $q=|Z^1(K/N,N)|/|N|^t$ is a negative power of the characteristic of $N$ because $q<1$ and the cocycles form a vector space. Each proper supplement is isomorphic to $K/N$, so the two counts for its faithful quotient are bounded by $b_{K/N},s_{K/N}$. Write $b=b_K$, $s=s_K$.

\emph{Suppose $|N|>2$ and $P\ge2/3$.}
When $m_D=m$ the factor $F$ does not increase. For smaller orbits it can increase by at most a factor $4/3$. Dividing~\eqref{eq:recur} by $F(K,A)W(m)$ and using Lemma~\ref{lem:complements} gives at most $q+(4/3)H_N\le2/3\le P$ on the right, with the bound on $H_N$ averaged over quotient tuples.

\emph{Suppose $|N|>2$ and $P=1/2$.}
This is the only remaining possibility for $|N|>2$. Lemma~\ref{lem:budget} gives $s_{K/N}\le s-1$ and the stronger bound $H_N\le33/m$ applies. Hence
\[
 \frac{P|\omega_t(K,A)|}{R_bW(m)}
     \le \frac12\left(1+\frac{128(s-1)}m\right)+\frac43\frac{33}m
     \le \frac12\left(1+\frac{128s}m\right).
\]
This is where counting the module types prevents a loss at each repetition of $P=1/2$.

\emph{Suppose $N=C_2$.}
The extension is a direct product, $b_{K/N}=b-1$ and $q=2^{b-1-t}$. If $K$ is elementary abelian, $A=1$ and $s=0$, and every complement also has zero module count. Indeed a finite $2$-group acting on a nonzero binary vector space has a nonzero fixed vector by orbit counting, so each simple module is trivial. Otherwise $H_N\le1/2$ by Lemma~\ref{lem:complements}. Divide the right side of~\eqref{eq:recur} by $W(m)(1+128s/m)$. For elementary abelian $K$ this gives at most $R_{b-1}(q+H_N)$, with $H_N\le1$. In the other case the bound is $R_{b-1}(q+\frac43 H_N)\le R_{b-1}(q+\frac23)$. Thus in both cases
\[
 \frac{P|\omega_t(K,A)|}{W(m)(1+128s/m)}
             \le R_{b-1}(q+1)=P R_b .
\]
This proves~\eqref{eq:induct}. Apply~\eqref{eq:potential}, the comparison between $W$ and $W_0$, and $W(m)\le W(2)$ for $m\ge2$ to conclude. In particular one may take $L_0=30\cdot 2^{(160.5)^2/2}$.
\end{proof}

\section{Estimating a single containment probability}\label{sec:risk}

The ambiguity has a direct statistical interpretation. First keep the finite pair fixed and let the number of independent batches increase.

\begin{proposition}[Risk at a fixed pair]\label{prop:risk}
For $k$ independent batches of length $t$, let $R_{k,t}(G,U)$ be the minimax squared error for estimating $\theta_U$. Let $M$ have one column for each $C\le G$, the conditional probability vector of the labelled tuple given $C$, and put $f(C)=\ind_{\{C\le U\}}$. Then
\[
 \lim_{k\to\infty} R_{k,t}(G,U)=\frac{\Delta_t(G,U)^2}{4},\qquad
 \frac{\Delta_t(G,U)}{2}=\min_g\|M^\top g-f\|_\infty ,
\]
where $g$ ranges over all real functions on tuples. Uniformly for all positive $k,t$,
\[
                  \sup_{G,U} R_{k,t}(G,U)\asymp k^{-1}+d_t^2 .
\]
\end{proposition}
\begin{proof}
Finite-dimensional norm duality identifies the minimum with the maximum of $f^\top v$ over $Mv=0$ and $\|v\|_1\le1$. Indeed the dual of the quotient by the range of $M^\top$ is its annihilator with the dual norm. Since every column sums to one, the two parts of $v$ have equal mass at most $1/2$. Normalizing gives two mixing laws with the same observations whenever $v\ne0$. Conversely half the difference of any two such laws is feasible.

Two indistinguishable laws attaining $\Delta_t(G,U)$ force risk at least $\Delta_t(G,U)^2/4$ by averaging the two squared errors. Averaging a minimizing $g$ over $k$ batches incurs at most $\|g\|_\infty^2/k$ beyond this value. For the uniform upper bound use the bounded score of Theorem~\ref{thm:main}. The ambiguity gives the $d_t^2$ lower bound, and the Bernoulli experiment in the proof of Theorem~\ref{thm:risk} below gives the $k^{-1}$ bound.
\end{proof}

\subsection{When the total number of elements is fixed}
Fix a budget $N$ of observed elements. For known $G,U$, a design is a deterministic list of positive batch lengths $t_1,\ldots,t_k$ chosen before sampling, with $\sum_i t_i\le N$. For each pair take the infimum over admissible designs and estimators of the supremum over $\pi$ of the mean squared error for $\theta_U(\pi)$. Write $R_N^{\rm eq}$ for the supremum of this value over finite groups and proper targets when all lengths must be equal, and $R_N^{\rm var}$ when lengths can differ. Thus the design can depend on the group and target.

\begin{theorem}[Risk under an element budget]\label{thm:risk}
As $N\to\infty$,
\[
              R_N^{\rm eq}\sim\frac{\sqrt{\log N}}{4N},
        \qquad R_N^{\rm var}=\Theta(N^{-1}).
\]
Maximum length $\sqrt{\log N}+O(1)$ suffices for risk $O(N^{-1})$ with variable lengths. Any family of designs achieving this uniform risk must have worst-case maximum length at least $\sqrt{\log N}-O(1)$.
\end{theorem}

\begin{proof}
Let $T$ be the smallest positive integer with $T(T+1)\ge\log N$. Then $T=\sqrt{\log N}+O(1)$ and $d_T^2\le1/N$. For this section write $Z_j=Z_{U,j}$ and $I=\ind_{\{C\le U\}}$.

\emph{Equal lengths.}
By~\eqref{eq:noise} and the triangle inequality for centered variables, the standard deviation of $Z_T$ is at most $1/2+O(2^{-T/2})$, uniformly over mixing laws. Averaging $\lfloor N/T\rfloor$ independent scores has squared bias $O(1/N)$ by~\eqref{eq:bias} and variance at most $(1+o(1))T/(4N)$.

\emph{Different lengths.}
Use the multilevel Monte Carlo allocation of Giles~\cite{Giles}. Put $Z_0=1$. On a batch of length $j$ compute
\[
      D_j=Z_j(X_1,\ldots,X_j)-Z_{j-1}(X_1,\ldots,X_{j-1}).
\]
Both scores refer to the same hidden $C$, hence $\E D_j^2=O(2^{-j})$ by comparison with $I$, also at $j=1$. Let $H=\sum_{j\ge1}\sqrt{j2^{-j}}$ and use $k_j=\lceil N\sqrt{2^{-j}/j}/(2H)\rceil$ independent batches at each $1\le j\le T$, independently across levels. The cost is at most $N/2+T(T+1)/2\le N$ for large $N$. Adding the level averages to one gives expectation $\E Z_T$ and variance
\[
             O\left(\sum_{j=1}^T\frac{2^{-j}}{k_j}\right)=O(N^{-1}).
\]
The maximum length is important here. The same allocation applied to all-membership indicators would give order $1/N$ with a maximum length of order $\log N$, by their conditional error probability at most $2^{-j}$.

\emph{One group for every design at a given budget.}
Take $G=\F_2^{\lceil\sqrt{\log N}\rceil+1}$ and $U=\{0\}$. If the maximum length $b$ is at most $\lceil\sqrt{\log N}\rceil$, embed the finite witness of Lemma~\ref{lem:binary} in a $(b+1)$-subspace. All shorter laws agree by marginalization, hence so do the entire data laws. Averaging the squared errors for the two possible parameter values gives a worst-case risk of at least
\begin{equation}\label{eq:lowerbudget}
             \frac{1}{4B_b^2}\ge c\,2^{-b(b+1)}
\end{equation}
for an absolute $c>0$. This proves the necessary maximum length for $O(1/N)$ risk. It also forces $b\ge(1-o(1))\sqrt{\log N}$ for risk $O(\sqrt{\log N}/N)$. Larger $b$ already satisfies both restrictions.

On this same group, restrict to mixtures of the trivial subgroup and $G$. An oracle revealing the $k$ hidden subgroups supplies $k$ Bernoulli observations and can simulate all the data. Its minimax risk is
\[
                       \frac{1}{4(\sqrt k+1)^2}.
\]
Indeed, for the number $Y$ of trivial subgroups, $(Y+\sqrt k/2)/(k+\sqrt k)$ has this constant risk and is the posterior mean under the $\mathrm{Beta}(\sqrt k/2,\sqrt k/2)$ prior. With $k\le N$ this gives the variable-length lower bound. For equal lengths any design competitive with the upper bound has $k\le N/b$ with $b\ge(1-o(1))\sqrt{\log N}$ as just proved. The oracle bound gives the matching factor $1/4$.
\end{proof}

\section{Testing simultaneous implications}\label{sec:test}

Suppose visible property $i$ means $C\le U_i$ for a specified subgroup $U_i\le G$. Write $U_S=\bigcap_{i\in S}U_i$, taking $U_\varnothing=G$. An implication $S\Rightarrow j$ holds on the support of $\pi$ exactly when its violation probability
\begin{equation}\label{eq:violate}
       v_\pi(S,j)=\theta_{U_S}(\pi)-\theta_{U_{S\cup\{j\}}}(\pi)
\end{equation}
is zero. For instance, if the $U_i$ are point stabilizers, the question is whether fixing every point of $S$ forces the subgroup to fix $j$. Learning implication theories from queries has been studied, for example, by Yarullin and Obiedkov~\cite{YO}. Here the observer receives random group elements and cannot query the truth of any implication.

Fix $m\ge1$ specified implications. For each we are promised that $v=0$ or $v\ge\gamma$, with $0<\gamma\le1/4$. All answers must be correct simultaneously with probability at least $1-\alpha$, where $0<\alpha\le1/4$. For each known group, property list and collection of $m$ queries, minimize the cost subject to the joint guarantee, then take the supremum over those inputs. The design may use these known inputs and the two tolerances. It must work for all mixing laws satisfying the promise and be fixed before observing data.

\begin{theorem}[Length and cost]\label{thm:test}
There are absolute constants $c,C>0$ such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\gamma<\delta_t^{(2)}$, in particular if $\gamma\le c d_t$, even the exact batch law can leave an implication undecided. If $\gamma\ge C d_t$, the optimal number of independent length-$t$ batches is
\begin{equation}\label{eq:fixed}
                    \Theta\left(\frac{2^{-t}+\gamma}{\gamma^2}
                                  \log\frac m\alpha\right).
\end{equation}
\item Over all predetermined lists of positive batch lengths, the optimal total number of observed elements is
\begin{equation}\label{eq:costquery}
                   \Theta\left(\frac{\log(1/\gamma)}{\gamma}
                                     \log\frac m\alpha\right).
\end{equation}
Put $s=\log(1/\gamma)$. A common length $\lceil s\rceil+2$ attains this order. For any fixed $K>0$, a procedure meeting the guarantee at cost at most $K\gamma^{-1}s\log(m/\alpha)$ on every input must use a batch of length at least $s-O_K(1)$ on some input.
\end{enumerate}
The least universally sufficient common length with unlimited batches is $\sqrt{2\log(1/\gamma)}+O(1)$ as $\gamma\downarrow0$.
\end{theorem}

\begin{proof}
\emph{A genuine violation event.}
For $\gamma<\delta_t^{(2)}$, choose a sufficiently large finite dimension $r$ in the construction of Theorem~\ref{thm:dyadic}. The two masses at the zero subgroup are zero and a number larger than $\gamma$. Replace each hidden $C$ by $C\times C_2$ in $\F_2^r\times C_2$. The new coordinate supplies independent fair bits, preserving equality of the data laws. Query whether containment in $\{0\}\times C_2$ implies containment in the trivial subgroup. The conclusion always fails, so the violation probability is exactly the original mass at zero. The extra factor matters because the trivial subgroup itself satisfies every containment property. Additional queries can be tautologies. Finally $1/B_t\ge d_t/\prod_{i\ge1}(1+2^{-i})$, so a sufficiently small positive $c$ works.

\emph{Simultaneous upper bound.}
For each query compute $Y=Z_{U_S,t}-Z_{U_{S\cup\{j\}},t}$ on the same batch. Its mean differs from $v$ by at most $2Ld_t$ by~\eqref{eq:violate} and~\eqref{eq:bias}. Comparing it with the violation indicator using~\eqref{eq:noise} gives
\[
                        \E Y^2\le 2v+8L2^{-t}.
\]
Choose $C$ large enough that the bias is at most $\gamma/8$. In a block of $\lceil C'(2^{-t}+\gamma)/\gamma^2\rceil$ independent batches compare the average with $\gamma/2$. The distance of its mean from the threshold is at least $3\gamma/8$ under the null and $3v/8$ under the alternative. Chebyshev's inequality gives error at most $1/8$ for a sufficiently large absolute $C'$. Use $h=\lceil2\log(m/\alpha)\rceil$ independent blocks and a majority vote, counting ties as errors for the bound. For any one query, the probability of at least $h/2$ bad blocks is at most $2^h(1/8)^{h/2}\le\alpha/m$. The union bound permits all queries to share every batch.

\emph{An explicit design for optimal total cost.}
There is a simpler test for this objective, with no dependence on the constants of the inverse estimate. Use batches of length $t_*=\lceil\log(4/\gamma)\rceil$. Record the event
\[
         X\in U_S^{t_*}\quad\text{and}\quad X\notin U_{S\cup\{j\}}^{t_*}.
\]
If $C\nleq U_S$ the first condition has probability at most $2^{-t_*}$. If $C\le U_{S\cup\{j\}}$ the second is impossible. On a violation the event has probability at least $1-2^{-t_*}$. Thus its marginal probability is at most $\gamma/4$ under the null and at least $3\gamma/4$ under the alternative. In each block of $\lceil96/\gamma\rceil$ batches compare the frequency with $\gamma/2$. By Bernoulli monotonicity it suffices to check the endpoints $\gamma/4$ and $3\gamma/4$. Chebyshev's inequality gives error at most
\[
           \frac{3\gamma/4}{(96/\gamma)(\gamma/4)^2}=\frac18 .
\]
The same $h$-block vote proves the upper bound in~\eqref{eq:costquery}.

\emph{Product lower bound.}
Take $G=\F_2^{m+1}$. In a hidden product subgroup the last coordinate is always the full factor. Independently for each $i\le m$ choose the zero factor with probability $\theta_i\in\{0,\gamma\}$ and the full factor otherwise. Query whether vanishing of coordinate $i$ forces vanishing of the last coordinate. Its violation probability is $\theta_i$. For a batch of length $t$, all information on coordinate $i$ is in the indicator of an all-zero string. Indeed the nonzero strings are conditionally uniform. The Bernoulli parameters under the two alternatives are
\[
                        p=2^{-t},\qquad q=p+(1-p)\gamma .
\]
This is a rare-component testing problem. Lee and Valiant~\cite{LV} study the cost of nonadaptive estimation of a rare coin type. Here we need the information at each batch length and the joint error for $m$ specified decisions.

Let $P,Q$ be the two one-coordinate data laws across the whole design. For a single batch the relative entropy in natural units satisfies
\[
 D_{\rm KL}\big(\mathrm{Bern}(p)\,\|\,\mathrm{Bern}(q)\big)
       \le\frac{(p-q)^2}{q(1-q)}
       \le C_1\frac{\gamma^2}{2^{-t}+\gamma}
\]
by $\ln x\le x-1$, $p\le1/2$ and $\gamma\le1/4$. Let $I$ denote the sum of the last bounds over the chosen lengths. Then $D_{\rm KL}(P\|Q)\le I$.

Give the $m$ parameters independent fair priors. Each parameter stays fixed across batches, while the hidden subgroup is redrawn each time. The posterior factors across coordinates. Its largest atom is the product of the largest coordinate atoms. Under the prior predictive law the coordinate data are independent, so taking expectations gives $(1-e)^m$ for the optimal joint success probability, with $e$ the one-coordinate Bayes error. Thus $e\le\alpha$ and $e\le-\ln(1-\alpha)/m\le4\alpha/(3m)$. We use the Bretagnolle--Huber bound (see~\cite{Canonne}). For completeness, Jensen's inequality gives $\sum_x\sqrt{P(x)Q(x)}\ge\exp(-I/2)$. Applying Cauchy--Schwarz to the product of the sum and difference of the two square roots gives
\[
    e=\tfrac12(1-\|P-Q\|_{\TV})
          \ge\tfrac12(1-\sqrt{1-\exp(-I)}),
       \qquad \|P-Q\|_{\TV}=\tfrac12\sum_x|P(x)-Q(x)|.
\]
It follows that $I\ge-\ln(4e(1-e))\ge\max\{\ln(4/3),\ln(3m/(16\alpha))\}$, hence $I\gtrsim\log(m/\alpha)$. This proves the lower bound in~\eqref{eq:fixed}.

For an arbitrary length $t$, the information bound per element satisfies
\[
               \frac{\gamma^2}{t(2^{-t}+\gamma)}
                     \lesssim \frac{\gamma}{\log(1/\gamma)} .
\]
For $t\ge\frac12\log(1/\gamma)$ use the second term in the denominator. Otherwise the left side is at most $\gamma^{3/2}$. Summing gives the lower bound in~\eqref{eq:costquery}. To see the restriction on the longest batch, let $b$ be the maximum length and $N$ the total cost on this product input. Since $2^t/t$ is nondecreasing on the positive integers,
\[
     \log(m/\alpha)\lesssim I\le C_1\gamma^2 N\, 2^b/b .
\]
If $N\le K\gamma^{-1}s\log(m/\alpha)$, then $1\lesssim K(s/b)2^{b-s}$. For $b<s/2$ the right side is at most $Ks2^{-s/2}$ up to a constant, which tends to zero. Hence $b\ge s/2$ for large $s$, and substitution gives $b\ge s-O_K(1)$.

Finally solving the two comparisons between $\gamma$ and $d_t$ in part (i) gives the asserted minimum length.
\end{proof}

\paragraph{Two sampling objectives.}
For $\gamma=2^{-s}$, the shortest sufficient length is $\sqrt{2s}+O(1)$. Taking such a length on the sufficient side of part (i) leaves $2^{-t}$ much larger than $\gamma$ in~\eqref{eq:fixed}. At $t=s+O(1)$ the two terms are comparable and the total cost has the optimal order in~\eqref{eq:costquery}. The result leaves a constant-factor transition region in $\gamma/d_t$. It does not address adaptive stopping within a batch, or assert a matching lower bound under a promise on every implication of a complete closure system.

\needspace{14\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.



\small
\begin{thebibliography}{99}

\bibitem{AG}
M. Aschbacher and R. M. Guralnick,
\href{https://doi.org/10.1016/0021-8693(84)90183-2}{Some applications of the first cohomology group},
\emph{J. Algebra} \textbf{90} (1984), 446--460.

\bibitem{BEJ}
A. Ballester-Bolinches, R. Esteban-Romero and P. Jim\'enez-Seral,
\href{https://doi.org/10.1007/s00025-022-01806-1}{Bounds on the number of maximal subgroups of finite groups},
\emph{Results Math.} \textbf{78} (2023), Article 35.

\bibitem{Brown}
K. S. Brown,
\href{https://doi.org/10.1006/jabr.1999.8221}{The coset poset and probabilistic zeta function of a finite group},
\emph{J. Algebra} \textbf{225} (2000), 989--1012.

\bibitem{Canonne}
C. L. Canonne,
\href{https://arxiv.org/abs/2202.07198}{A short note on an inequality between KL and TV},
arXiv:2202.07198 (2022).

\bibitem{CDV}
A. Chen, A. De and A. Vijayaraghavan,
\href{https://proceedings.mlr.press/v132/chen21a.html}{Learning a mixture of two subspaces over finite fields},
\emph{Proc. Mach. Learn. Res.} \textbf{132} (2021), 481--504.

\bibitem{Cho98}
S. Cho,
\href{https://doi.org/10.1016/S0024-3795(98)10062-9}{Minimal null designs of subspace lattice over finite fields},
\emph{Linear Algebra Appl.} \textbf{282} (1998), 199--220.

\bibitem{Cho}
S. Cho,
\href{https://doi.org/10.1007/s004939970009}{On the support size of null designs of finite ranked posets},
\emph{Combinatorica} \textbf{19} (1999), 589--595.

\bibitem{DL}
F. Dalla Volta and A. Lucchini,
\href{https://doi.org/10.1017/S1446788700001312}{Finite groups that need more generators than any proper quotient},
\emph{J. Austral. Math. Soc. Ser. A} \textbf{64} (1998), 82--91.

\bibitem{Giles}
M. B. Giles,
\href{https://doi.org/10.1017/S096249291500001X}{Multilevel Monte Carlo methods},
\emph{Acta Numer.} \textbf{24} (2015), 259--328.

\bibitem{Hall}
P. Hall,
\href{https://doi.org/10.1093/qmath/os-7.1.134}{The Eulerian functions of a group},
\emph{Quart. J. Math. Oxford Ser.} \textbf{7} (1936), 134--151.

\bibitem{Krotov}
D. S. Krotov,
\href{https://doi.org/10.1016/j.disc.2017.08.012}{The minimum volume of subspace trades},
\emph{Discrete Math.} \textbf{340} (2017), 2723--2731.

\bibitem{LV}
J. C. H. Lee and P. Valiant,
\href{https://doi.org/10.1137/1.9781611976465.25}{Uncertainty about uncertainty: Optimal adaptive algorithms for estimating mixtures of unknown coins},
in \emph{Proc. ACM--SIAM Symposium on Discrete Algorithms}, 2021, 414--433.

\bibitem{Li}
Y. Li,
\emph{Identifiability and sharp stability of subgroup containment probabilities in finite groups},
manuscript.

\bibitem{PW}
Y. Polyanskiy and Y. Wu,
\href{https://doi.org/10.1214/25-AOS2498}{Dualizing Le Cam's method for functional estimation I: General theory},
\emph{Ann. Statist.} \textbf{54} (2026), 1--24.

\bibitem{SS}
A. A. Sherstov and A. A. Storozhenko,
\href{https://doi.org/10.1109/FOCS61266.2024.00035}{The communication complexity of approximating matrix rank},
in \emph{Proc. 65th IEEE Symposium on Foundations of Computer Science}, 2024, 433--462.
Full version \href{https://arxiv.org/abs/2410.20094}{arXiv:2410.20094}.

\bibitem{VSait}
R. A. Vandermeulen and R. Saitenmacher,
\href{https://doi.org/10.1109/TIT.2024.3367433}{Generalized identifiability bounds for mixture models with grouped samples},
\emph{IEEE Trans. Inform. Theory} \textbf{70} (2024), 2746--2758.

\bibitem{VS}
R. A. Vandermeulen and C. D. Scott,
\href{https://doi.org/10.1214/18-AOS1762}{An operator theoretic approach to nonparametric mixture models},
\emph{Ann. Statist.} \textbf{47} (2019), 2704--2733.

\bibitem{WY}
Y. Wu and P. Yang,
\href{https://doi.org/10.1561/0100000095}{Polynomial methods in statistical inference: Theory and practice},
\emph{Found. Trends Commun. Inf. Theory} \textbf{17} (2020), 402--586.

\bibitem{YO}
R. Yarullin and S. Obiedkov,
\href{https://doi.org/10.1016/j.ijar.2020.08.011}{From equivalence queries to PAC learning: The case of implication theories},
\emph{Internat. J. Approx. Reason.} \textbf{127} (2020), 1--16.

\end{thebibliography}
\end{document}